\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,needspace,fancyhdr,xcolor}
\definecolor{ink}{RGB}{24,67,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Markov kernels with variable Pearson output shape},pdfauthor={Etsuo Kato},pdfsubject={Classification of Markov kernels acting on Pearson location-scale families},pdfkeywords={Markov kernels, Pearson distributions, location-scale families, Cauchy distribution, real analytic functions}}
\title{\vspace{-2em}\LARGE\bfseries Markov kernels with variable Pearson output shape}
\author{Etsuo Kato}
\date{3 January 2027}
\newcounter{result}
\newcommand{\resulthead}[2]{\refstepcounter{result}\label{res:#1}\textbf{#2~\theresult}}
\begin{document}
\maketitle
\begin{abstract}
Suppose a Borel Markov kernel sends a fixed full-line Pearson IV or VII location-scale family into the union of all such families on a set of states of Hausdorff dimension greater than one. We prove that the output shape is constant throughout the upper half-plane. For a non-Cauchy source, only fixed rows and deterministic affine maps occur, while every nonconstant output from a Cauchy source is Cauchy. The proof combines two-state density comparisons, local analytic coordinates and continuation around a complex singularity. Even at two isolated test states, Pearson outputs must have the same exponent. In contrast, on the centered scale curve we construct, for every source shape and every output exponent, a kernel that varies the output skewness parameter while keeping location and scale fixed. Small trigonometric perturbations in log scale can also vary all three of these parameters simultaneously.

\end{abstract}
\begingroup\small\noindent \textbf{2020 Mathematics Subject Classification.} Primary 60E05. Secondary 62B15, 31A05, 26E05.


\endgroup
\section{The question and the classification}\label{sec:1}

Let $K$ be a Borel Markov kernel on $\mathbb R$. Write
\[
 (\mu K)(B)=\int K(x,B)\,\mu(dx),\qquad
 P_z^\theta g=\int g\,dP_z^\theta,
\]
and let $\delta_a$ denote unit mass at $a$. We identify kernels that agree outside a single Lebesgue null set of inputs. A kernel preserves a family if it sends every member into that family. Surjectivity is not required.

Write $\mathbb H=\{m+is:m\in\mathbb R,\ s>0\}$ and $\theta=(\alpha,\eta)$ with $\alpha>1/2$ and $\eta\in\mathbb R$. Define
\[
 p_z^\theta(x)=\frac{c_\theta}{s}(1+t^2)^{-\alpha}
                  e^{\eta\arctan t},\qquad t=(x-m)/s.
\]
Let $P_z^\theta$ be this probability law, $\mathcal P_\theta$ its location-scale orbit, and $\mathcal P$ the union over all shapes. The Cauchy shape is $\theta_0=(1,0)$. Put $\bar\theta=(\alpha,-\eta)$. Here $c_\theta$ normalizes the density. For a set of shapes $S$, write $\bar S=\{\bar\theta:\theta\in S\}$.

A comparison of statistical experiments asks whether a single randomization can simulate a second experiment at every state. For location and scale experiments see Stone \cite{stone} and Goel and DeGroot \cite{goel}. Here the target location, scale and even shape may depend on the source state, with no regularity assumed. The fixed-shape classification \cite[Proposition~6.5(1)]{kato} requires the source and target orbits to coincide. We answer the first question in \cite[Section~8]{kato} for a fixed Pearson source, and recover the fixed-shape result as a special case.

\par\Needspace{15\baselineskip}\noindent \resulthead{1}{Theorem}\textbf{ (positive-area test).} Fix $\theta$ and a Borel Markov kernel $K$ on $\mathbb R$. Suppose that $Q_z=P_z^\theta K$ belongs to $\mathcal P$ for every $z$ in a measurable set $T\subset\mathbb H$ of positive planar Lebesgue measure. Then $Q_z\in\mathcal P$ throughout $\mathbb H$, with a single output shape. Exactly one of the following holds.

\begin{enumerate}
\item The map $z\mapsto Q_z$ is constant, say $Q_z=Q$, and $K(x,\cdot)=Q$ almost everywhere. Every $Q\in\mathcal P$ occurs.
\item The map is nonconstant and $\theta\ne\theta_0$. Then $K(x,\cdot)=\delta_{cx+d}$ almost everywhere for $c,d\in\mathbb R$ with $c\ne0$. The output location and scale are $cm+d$ and $|c|s$. The output shape is $\theta$ for $c>0$ and $\bar\theta$ for $c<0$.
\item The map is nonconstant and $\theta=\theta_0$. Then $Q_z=P^{\theta_0}_{F(z)}$ for a nonconstant holomorphic or antiholomorphic map $F:\mathbb H\to\mathbb H$. Each such map determines a unique kernel up to our equivalence \cite[Theorem~6.1]{kato}.
\end{enumerate}

All three descriptions are sufficient. In particular, testing on any nonempty open set suffices. Proposition~\ref{res:7} yields the Hausdorff dimension formulation in the abstract and explains why dimension one alone does not suffice. For the deterministic Cauchy case see Letac \cite{letac}.

Lemma~\ref{res:4} shows that even two Pearson outputs must share their exponent. On the centered scale curve Theorem~\ref{res:8} lets the skewness parameter vary for every source shape. Corollary~\ref{res:10} allows location, scale and skewness to vary simultaneously while the exponent stays fixed. Section~\ref{sec:7} gives monotone examples for symmetric sources.

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{2}{Corollary}\textbf{.} Let $S$ contain a non-Cauchy shape. A kernel preserves $\mathcal P_S=\bigcup_{\theta\in S}\mathcal P_\theta$ exactly when it has a fixed row in $\mathcal P_S$, or has rows $\delta_{cx+d}$ with $c>0$, or has rows $\delta_{cx+d}$ with $c<0$ and $\bar S=S$.

\par\smallskip\noindent\emph{Proof.} Apply Theorem~\ref{res:1} on one non-Cauchy orbit. The resulting row identity holds for all other orbits by absolute continuity. Since distinct shapes give disjoint orbits by the pole calculation in Section~\ref{sec:2}, a negative slope requires $\bar S\subseteq S$. Reflection carries $S$ into $S$ exactly when it carries it onto $S$, since reflection is involutive.\nobreak\hspace{0.7em}\hfill$\square$

For example, two symmetric shapes with distinct exponents cannot be interchanged by a nonconstant channel. Adding a non-Cauchy orbit to the Cauchy family excludes every non-affine Cauchy-preserving kernel with nonconstant output. Fixed Cauchy rows still preserve the enlarged family.

\section{Recovering analytic parameters from a set of positive area}\label{sec:2}

Write $\nabla=(\partial_m,\partial_s)$ and $\Delta=\partial_m^2+\partial_s^2$. Put $\beta=(\eta/2,1-\alpha)$ and
\[
 L_\beta=\tfrac12\Delta+s^{-1}\beta\cdot\nabla .
\]
The operator $s^2L_\beta$ is the hyperbolic diffusion generator of Baldi et al. \cite[p. 588]{baldi} with $\mu=-\eta/2$ and $\nu=\alpha-1/2$. Their hitting density is the Pearson density above.

For every bounded measurable real or complex function $g$, $z\mapsto P_z^\theta g$ is real analytic and annihilated by $L_\beta$. Indeed, for a threshold $y$, put $t=(y-m)/s$ and let $f$ be the standardized source density. Applying $2s^2L_\beta$ to the distribution function gives
\[
 (1+t^2)f'(t)+(2\alpha t-\eta)f(t)=0.
\]
This follows from $f'(t)/f(t)=(\eta-2\alpha t)/(1+t^2)$. Differentiation in $y$ gives the density equation, which we integrate against $g$. For analyticity, complexify $m,s$ in a small polydisk about any real state. Up to a constant the density is $s^{2\alpha-1}$ times powers of $s\pm i(x-m)$ with exponents $-\alpha\pm\eta/(2i)$ in matching order. We use principal branches. The factors stay in the right half-plane and the integrand is locally dominated by $C(1+|x|)^{-2\alpha}$. This also justifies differentiation. Output distribution functions thus have these properties with $g(x)=K(x,(-\infty,y])$.

For an output density $q$ with location-scale parameter $w=u+iv$ and shape $(A,E)$, the logarithmic derivative is
\[
 \frac{q'(y)}{q(y)}=\frac{-2A(y-u)+Ev}{(y-u)^2+v^2}.
\]
Its two poles have nonzero residues. They determine $w$, and the numerator then determines the shape. The four parameter derivatives of the density are linearly independent. Indeed, differentiating this rational function in a real parameter direction gives double poles encoding the displacement of each pole. If the density derivative vanishes, these displacements vanish, and the remaining numerator variation forces both shape variations to vanish. The same independence holds for the four derivatives of the distribution function by differentiation in $y$.

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{3}{Lemma}\textbf{ (local parametrization).} Let $(Q_z)_{z\in\mathbb H}$ be probability laws on $\mathbb R$ such that \mbox{$z\mapsto Q_z((-\infty,y])$} is real analytic for every real $y$. Let $T\subset\mathbb H$ be measurable with positive area. Suppose that for every $z\in T$, $Q_z$ belongs to one fixed family parametrized by an open subset of $\mathbb R^k$. Assume that the distribution functions of the family at fixed thresholds are real analytic in the parameters and that the $k$ parameter derivatives are linearly independent as functions of the threshold at every parameter. Then on some open disk in $\mathbb H$ there is a real analytic parameter map representing $Q_z$ in that family.

\par\smallskip\noindent\emph{Proof.} At each parameter, the vectors of derivatives as the threshold varies span $\mathbb R^k$. Choose $k$ thresholds giving an invertible Jacobian. The corresponding evaluation map has a real analytic inverse on an open image $W$ of a parameter neighborhood $\mathcal U$. Take a countable subcover.

For each chart let $h(z)$ be the vector of output probabilities at its chosen thresholds. On $h^{-1}(W)$ the inverse defines a candidate parameter $p(z)$. For each rational $y$ the difference between the actual output distribution function and the candidate distribution function at $y$ is real analytic there. The common zero set is relatively closed in $h^{-1}(W)$ and is exactly the set where the candidate law equals $Q_z$, by right continuity.

Cover each $h^{-1}(W)$ by countably many open disks contained in it. For each $z\in T$, a parameter representing $Q_z$ belongs to at least one selected $\mathcal U$, and the corresponding inverse recovers it at $z$. Thus the common zero sets on these disks together cover $T$. On at least one disk the common zero set has positive area. The zero-set theorem for real analytic functions \cite{mityagin} makes every difference identically zero on this disk.\nobreak\hspace{0.7em}\hfill$\square$

For Pearson laws the required analyticity includes the shape variables. Complexify $(u,v,A,E)$ near any real parameter. The same powers as above, now with exponents $-A\pm E/(2i)$, have product bounded by $C(1+|y|)^{-2a}$ for some $1/2<a<\inf\Re A$ on a small polydisk. Indeed, the two bases have moduli comparable to $1+|y|$, bounded arguments and exponents whose sum is $-2A$. The normalizing integral is holomorphic and locally nonzero by positivity at the center. Dividing the half-line integral by this integral proves the claim. Lemma~\ref{res:3} therefore supplies a disk even when $T$ has empty interior.

\section{Two-state comparison and constancy of shape}\label{sec:3}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{4}{Lemma}\textbf{ (two-state comparison).} Fix the source shape $\theta$ and any two states $z_1,z_2\in\mathbb H$. Let $c,C$ be the infimum and supremum of $p_{z_1}^\theta/p_{z_2}^\theta$. Then $0<c\le C<\infty$ and $cQ_{z_2}\le Q_{z_1}\le CQ_{z_2}$. If the outputs are Pearson laws of shapes $(A_j,E_j)$, then
\[
 A_1=A_2,\qquad |E_1-E_2|\le \pi^{-1}\log(C/c).
\]

\par\smallskip\noindent\emph{Proof.} Write $s_j=\Im z_j$. The continuous positive ratio $p_{z_1}^\theta/p_{z_2}^\theta$ tends to $(s_1/s_2)^{2\alpha-1}$ at both ends of the line. Thus the claimed bounds on $c,C$ hold, and
\[
 cP_{z_2}^\theta\le P_{z_1}^\theta\le CP_{z_2}^\theta
 \quad\Longrightarrow\quad
 cQ_{z_2}\le Q_{z_1}\le CQ_{z_2},
\]
by integration against $K(x,B)$ for each Borel set $B$. For Pearson outputs the continuous densities satisfy the same inequalities everywhere. As $y\to+\infty$ their ratio is asymptotic to a positive constant times $y^{-2(A_1-A_2)}$, so $A_1=A_2$. At the two ends of the line the ratio therefore tends to $\kappa\exp(\pm\pi(E_1-E_2)/2)$ with the same $\kappa>0$. Both limits belong to $[c,C]$. Dividing the larger by the smaller proves the bound.\nobreak\hspace{0.7em}\hfill$\square$

The quantity $\log(C/c)$ is the Hilbert projective distance between the input laws. The comparison uses the nonexpansion of this distance under positive linear maps (see \cite{cohen}). On a vertical line it yields, for every source shape,
\[
 |E(s_1)-E(s_2)|\le
 \frac{\sqrt{4\alpha^2+\eta^2}}{\pi}\,|\log(s_1/s_2)|
\]
whenever both outputs are Pearson. Indeed, at fixed $x,m$, putting $\phi=\arctan((x-m)/s)$ gives
\[
 \partial_{\log s}\log p^\theta_{m+is}(x)
 =\alpha-1-\alpha\cos(2\phi)-(\eta/2)\sin(2\phi).
\]
Its oscillation over $x$ is at most $\sqrt{4\alpha^2+\eta^2}$. Integrating with respect to $\log s$ bounds the oscillation of the log density ratio as claimed.

Consequently the exponent is constant on any nonempty collection of Pearson outputs, with no condition on the test set. To control the skewness parameter we now use the disk supplied by Lemma~\ref{res:3}.

Write the output density as $q(y)$, with location-scale parameter $w=u+iv$ and shape $(A,E)$ depending on the source state. Differentiating the threshold equation yields $L_\beta q=0$. With $\ell=\log q$ we obtain
\[
 0=L_\beta\ell+\tfrac12\sum_{j=m,s}(\partial_j\ell)^2 .
\]
At a fixed source point, $\ell$ is a sum of a term independent of $y$ and
\[
 a_+\log(v+i(y-u))+a_-\log(v-i(y-u)),\qquad
 a_\pm=-A\pm E/(2i).
\]
All source derivatives of the logarithms themselves are rational in $y$. Continue the identity along a loop around just the first zero, repeated $n$ times. Only its logarithm changes, by $2\pi i n$. The quadratic coefficient in $n$ vanishes, so $\sum_j(\partial_j a_+)^2=0$. By Lemma~\ref{res:4}, $\nabla A=0$ on the disk. The complex identity therefore reduces to
\[
 -\tfrac14\bigl((\partial_m E)^2+(\partial_s E)^2\bigr)=0.
\]
Since $E$ is real, $\nabla E=0$. The continuation concerns the identity of analytic germs after source differentiation, so it requires no single-valued continuation of the density. Both shape parameters are constant on the disk.

\section{Comparing the two fixed operators}\label{sec:4}

Let $\gamma=(E/2,1-A)$ and $F=(u,v)$. If $F$ is constant on the disk, the output law is constant throughout $\mathbb H$ by real analyticity of each threshold probability. Otherwise restrict to a smaller disk where $DF\ne0$. Rows of $DF$ correspond to $u,v$ and columns to $m,s$.

The chain rule gives an operator at $F(z)$ annihilating every target threshold probability, with second-order matrix $M=DF\,DF^\top$ (using the factor $1/2$) and drift $b=L_\beta F$. This is the local operator comparison familiar from harmonic morphisms \cite{fuglede,oksendal}. Here we need only thresholds. We give the calculation underlying \cite[Lemma~3.2]{kato} directly in our coordinates, so no quartile normalization is needed.

Write $t=(y-u)/v$ and $f$ for the standardized target density. Multiplication of the threshold equation by $2v^2/f(t)$ gives
\[
 (M_{11}+2M_{12}t+M_{22}t^2)\frac{-2At+E}{1+t^2}
 +2M_{12}+2M_{22}t-2v(b_1+b_2t)=0.
\]
The numerator $-2At+E$ is nonzero at both $i$ and $-i$. Thus the quadratic factor is divisible by $1+t^2$. Since $M$ is positive semidefinite and nonzero, coefficient comparison yields
\[
 DF\,DF^\top=\lambda I,\qquad L_\beta F=\lambda\gamma/v,\qquad \lambda>0.
\]
Thus $DF=rO$ for $r=\sqrt\lambda$ and orthogonal $O$. Locally the sign of the determinant is fixed, so $F$ is holomorphic or antiholomorphic and $\Delta F=0$. Consequently
\[
 O\beta=(rs/v)\gamma .
\]
If one drift is zero so is the other. For two zero drifts the output is locally Cauchy. To extend this conclusion globally, use \cite[Corollary~6.2]{kato}: Cauchy output on a set of positive area implies preservation of the whole Cauchy family. The kernel correspondence and its converse follow from \cite[Theorem~6.1]{kato}.

For nonzero drifts, taking norms gives $rs/v=|\beta|/|\gamma|$, a constant. The determinant sign and the image of one nonzero vector fix $O$ in dimension two. Commutation of the mixed partials of $F$ forces both derivatives of $r$ to vanish, because the columns of $O$ are independent. Hence $v=\kappa s$ for some $\kappa>0$. The second row of $DF$ is $(0,\kappa)$ and has norm $r$, so $\kappa=r$ and the second row of $O$ is $(0,1)$. We obtain $v=rs$, $u=\pm rm+d$ and $\gamma=O\beta$. These laws are realized by the asserted affine rows. Analytic continuation extends the equality of output laws globally.

For the constant and affine cases we now have equality with the proposed kernel at every positive scale, even if the test set stays away from the boundary. For rational $y$ recover $K(x,(-\infty,y])$ by letting the input scale decrease to zero at almost every location. The source kernels are approximate identities dominated by rescalings of the integrable envelope $C(1+|t|)^{-2\alpha}$. Lebesgue differentiation and a countable union of exceptional sets give common row recovery, also in the constant case. This proves Theorem~\ref{res:1}.\nobreak\hspace{0.7em}\hfill$\square$

\section{Additional output laws and smaller test sets}\label{sec:5}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{5}{Proposition}\textbf{.} In Theorem~\ref{res:1} allow the output on $T$ to belong to the union of $\mathcal P$, all nondegenerate Gaussian laws and all point masses. The only additional possibilities are fixed Gaussian rows and fixed point-mass rows.

\par\smallskip\noindent\emph{Proof.} Lemma~\ref{res:4} compares every pair of outputs in both directions by finite positive factors. A point mass can therefore occur only if every output is the same point mass. A Gaussian and a Pearson law cannot both occur, since the Gaussian-to-Pearson density ratio tends to zero at infinity. Two nondegenerate Gaussian outputs must coincide because their log density ratio is a bounded polynomial of degree at most two, hence constant, and both integrate to one.

Thus either Theorem~\ref{res:1} applies or the output law is constant on $T$. In the latter case each threshold probability is constant throughout $\mathbb H$ by \cite{mityagin}, and row recovery as in Section~\ref{sec:4} completes the proof.\nobreak\hspace{0.7em}\hfill$\square$

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{6}{Example}\textbf{ (centered scale curve).} Take $\theta=(\alpha,0)$ with $\alpha\ne1$. The kernel $\tfrac12(\delta_x+\delta_{-x})$ fixes every $P_{is}^\theta$ by symmetry, although it is neither a constant kernel nor a deterministic one.

A second kernel changes the exponent. This construction also applies to $\alpha=1$. For related multiplicative kernels based on beta-gamma identities see Carmona, Petit and Yor \cite{carmona}. Fix $1/2<\alpha'<\alpha$. Let $U$ have the beta distribution with parameters $\alpha'-1/2$ and $\alpha-\alpha'$, independently of the input. For $K(x,\cdot)=\operatorname{Law}(x/\sqrt U)$ we have
\[
 P_{is}^{(\alpha,0)}K=P_{is}^{(\alpha',0)}\qquad(s>0).
\]
Indeed, for $X\sim P_{is}^{(\alpha,0)}$ the change of variable $r=(X/s)^2$ gives density proportional to \mbox{$r^{-1/2}(1+r)^{-\alpha}$} on $r>0$. Thus $(X/s)^2$ has the law of $G_{1/2}/G_{\alpha-1/2}$ for independent unit-rate gamma variables indexed by shape, independent also of $U$. The product $UG_{\alpha-1/2}$ has law $G_{\alpha'-1/2}$: the sum and first proportion of two independent unit-rate gamma variables of shapes $\alpha'-1/2$ and $\alpha-\alpha'$ are independent with the required gamma and beta laws. The numerator remains independent of this product. Taking the ratio and using symmetry proves the formula.

The output exponent can thus differ from the input exponent, although Lemma~\ref{res:4} shows that it cannot vary between test states.

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{7}{Proposition}\textbf{ (test sets beyond positive area).} Theorem~\ref{res:1} and Proposition~\ref{res:5} hold for every $T\subset\mathbb H$ that cannot be covered by countably many one-dimensional real analytic submanifolds of $\mathbb H$. In particular, $\dim_{\mathrm H} T>1$ suffices, with no measurability assumption. The dimension condition cannot in general be weakened to $\dim_{\mathrm H} T\ge1$.

\par\smallskip\noindent\emph{Proof.} We adapt the zero-set argument of \cite{mityagin}, also discussed in \cite[Theorem~5.7]{bianchi}. On a connected disk a nonzero real analytic function has finite order of vanishing at each zero. If that order is $k$, some derivative $g$ of order $k-1$ vanishes there with nonzero gradient. Each regular locus $\{g=0,\ \nabla g\ne0\}$ is a real analytic curve by the implicit function theorem. There are only countably many derivatives, so these loci cover the zero set.

In Lemma~\ref{res:3}, if every disk had at least one threshold difference not identically zero, the common zero sets would admit such a countable cover, and so would $T$. Thus one disk gives the required parametrization. The rest of Theorem~\ref{res:1} applies unchanged, since the Cauchy test in Section~\ref{sec:4} is applied on a disk. For Proposition~\ref{res:5}, Lemma~\ref{res:4} again rules out mixed types. If the law is constant on $T$, the same zero-set argument applied to each threshold difference from that law gives global constancy.

Each curve is covered by countably many locally Lipschitz charts, so the union has Hausdorff dimension at most one. The vertical ray in Example~\ref{res:6} has dimension one, and its first kernel violates the classification for a non-Cauchy symmetric source. This proves sharpness of the dimension threshold.\nobreak\hspace{0.7em}\hfill$\square$

\par\medskip\Needspace{4\baselineskip}\noindent \textbf{Remark (a sufficient curve).} Let $g:(0,\infty)\to\mathbb R$ be smooth and real analytic on no nonempty open interval. Its graph $T=\{g(s)+is:s>0\}$ has dimension one and satisfies the hypothesis of Proposition~\ref{res:7}. Indeed, each analytic submanifold in a proposed countable cover can be exhausted by countably many compact pieces. Their inverse images under the graph parametrization are closed. By Baire's theorem one contains an open interval. Along that arc the tangent has nonzero vertical component, so the analytic inverse function theorem makes $s$ a local analytic coordinate and forces $g$ to be analytic there.

\clearpage\section{Variable skewness for every source shape}\label{sec:6}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{8}{Theorem}\textbf{.} Fix any source shape $\theta=(\alpha,\eta)$ and any $A>1/2$. For every sufficiently large $\omega>0$ and all sufficiently small $\varepsilon>0$ (depending on $\theta,A,\omega$), there exists a Borel Markov kernel $K$ on $\mathbb R$ with
\[
 P^\theta_{is}K=P_i^{(A,\varepsilon\cos(\omega\log s))}\qquad(s>0).
\]
When $\eta=0$, every $\omega>0$ is admissible. The kernel is independent of $s$. Both output location and output scale are fixed.

The construction expands the output density in the skewness parameter and recovers each power of the cosine by averaging a bounded function of the observation. For background on Mellin inversion in scale mixtures see Belomestny, Morozova and Panov \cite{belomestny}. Here we need a bound on the reciprocal of the Mellin transform at the harmonics of a chosen frequency to ensure positivity of the resulting kernel.

\Needspace{8\baselineskip}\subsection{A one-sided Mellin transform}\label{sec:6.1}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{9}{Lemma}\textbf{.} Put
\[
 \mu(\lambda)=\int_0^\infty x^{i\lambda}p_i^\theta(x)\,dx,\qquad
 \rho=\alpha+i\eta/2.
\]
As $\lambda\to+\infty$,
\[
 \mu(\lambda)\sim
 \frac{2\pi D}{\Gamma(\rho)}\lambda^{\rho-1}e^{-\pi\lambda/2},
 \qquad D=ic_\theta\,2^{-\bar\rho}e^{-i\pi\rho/2}.
\]
Consequently there are $C\ge1$ and $\Lambda>0$ such that for $|\lambda|\ge\Lambda$ the transform is nonzero and $|\mu(\lambda)|^{-1}\le Ce^{2|\lambda|}$. If $\eta=0$, $\Lambda$ may be chosen arbitrarily small.

\par\smallskip\noindent\emph{Proof.} With $x=e^\xi$ the transform is $\int_{\mathbb R} e^{i\lambda \xi}f(\xi)\,d\xi$, where
\[
 f(z)=c_\theta e^z(1+ie^z)^{-\rho}(1-ie^z)^{-\bar\rho}.
\]
Both bases avoid the nonpositive real axis on $|\Im z|<\pi/2$, so we use principal powers. Write $z=\xi+i\beta_0$. For every $d>0$, uniformly over $|\beta_0|<\pi/2$,
\[
 |f(z)|+|f'(z)|\le C_{d,\theta}
 \begin{cases}
 e^\xi,&\xi\le-d,\\
 e^{-(2\alpha-1)\xi},&\xi\ge d .
 \end{cases}
\]
Indeed, $|1\pm ie^z|\ge|e^\xi-1|$ and the principal arguments are bounded. On these two regions the factors $e^z/(1\pm ie^z)$ in the logarithmic derivative are uniformly bounded as well. Thus the estimates persist as the contour approaches the edge of the strip.

Integrate by parts once and shift the contour to height $b_\lambda=\pi/2-1/\lambda$ for $\lambda>1$. This gives
\[
 \mu(\lambda)=-\frac{e^{-b_\lambda\lambda}}{i\lambda}
 \int_{\mathbb R}e^{i\lambda \xi} f'(\xi+i b_\lambda)\,d\xi .
\]
The shift stays strictly below the singularity. The derivative gives an integrable majorant after rescaling, including when $1/2<\alpha\le1$.

Near $z_0=i\pi/2$, put $\zeta=z-z_0$. Since $1+ie^z=1-e^\zeta$ and $1-ie^z=1+e^\zeta$, on the lower half of a small disk we have
\[
 f(z)=D(i\zeta)^{-\rho}h(\zeta),\qquad h(0)=1,
\]
where $h$ is holomorphic across zero. Indeed, factor $1-e^\zeta=i(i\zeta)(e^\zeta-1)/\zeta$ and check the branch on the negative imaginary radius. For some fixed small $d>0$, $|f'(\xi+i b_\lambda)|\le C_1|\xi-i/\lambda|^{-\alpha-1}$ when $|\xi|<d$ and $\lambda$ is large. On $|\xi|\ge d$ the integral of $|f'|$ is uniformly bounded, by the exponential tails and separation from the singularity.

With $t=\lambda \xi$ we have
\[
 \lambda^{-\rho-1} f'(t/\lambda+i b_\lambda)
 \longrightarrow -i\rho D(1+it)^{-\rho-1}.
\]
On $|t|<d\lambda$ the left side is dominated by $C_2(1+t^2)^{-(\alpha+1)/2}$. The omitted part of the original integral after division by $\lambda^\rho$ is $O(\lambda^{-\alpha})$. Dominated convergence now gives
\[
 \lim_{\lambda\to\infty}\lambda^{-\rho}
 \int_{\mathbb R}e^{i\lambda \xi}f'(\xi+i b_\lambda)\,d\xi
 =-i\rho D\int_{\mathbb R}e^{it}(1+it)^{-\rho-1}\,dt
 =-i\rho D\,\frac{2\pi e^{-1}}{\Gamma(\rho+1)}.
\]
For the last equality, apply Fourier inversion at $r=1$ to $\mathbf 1_{\{r>0\}}r^\rho e^{-r}$. Its transform
\[
 \int_0^\infty r^\rho e^{-r}e^{-itr}\,dr
 =\Gamma(\rho+1)(1+it)^{-\rho-1}
\]
is integrable in $t$ since $\Re\rho=\alpha>0$. Now $e^{-b_\lambda\lambda}=e\,e^{-\pi\lambda/2}$ and $\Gamma(\rho+1)=\rho\Gamma(\rho)$ give the stated asymptotic. The coefficient is nonzero, and $\mu(-\lambda)=\overline{\mu(\lambda)}$. Since $\pi/2<2$, the reciprocal bound follows for large $|\lambda|$.

For $\eta=0$ the beta integral gives
\[
 \mu(\lambda)=
 \frac{\Gamma(1/2+i\lambda/2)\Gamma(\alpha-1/2-i\lambda/2)}
 {2\Gamma(1/2)\Gamma(\alpha-1/2)}.
\]
It has no real zeros. Continuity on compact intervals gives the estimate for every $\Lambda>0$.\nobreak\hspace{0.7em}\hfill$\square$

\Needspace{8\baselineskip}\subsection{Construction of the kernel}\label{sec:6.2}

\par\smallskip\noindent\emph{Proof of Theorem~\ref{res:8}.} Write $q_E$ for the density of $P_i^{(A,E)}$ and set
\[
 N(E)=\int_{\mathbb R}(1+y^2)^{-A}\exp(E\arctan y)\,dy.
\]
This is entire because $\arctan y$ is bounded and $A>1/2$. Since $N(0)>0$, choose $R>0$ so that $N$ has no zeros on $|E|\le R$. The ratio $q_E(y)/q_0(y)=N(0)\exp(E\arctan y)/N(E)$ is uniformly bounded there by some $M$. Cauchy's estimates yield
\[
 \frac{q_E(y)}{q_0(y)}=1+\sum_{n\ge1}a_n(y)E^n,\qquad
 |a_n(y)|\le MR^{-n},\qquad \int_{\mathbb R}a_n(y)q_0(y)\,dy=0 .
\]
The expansion holds for $|E|<R$. Its coefficients are continuous and real valued. The integral identities follow by integrating the locally uniformly convergent expansion.

Choose $\omega\ge\Lambda$ as in Lemma~\ref{res:9}. Set $b_0(x)=1$ and for each nonzero integer $j$ set
\[
 b_j(x)=
 \begin{cases}
 x^{ij\omega}/\mu(j\omega),& x>0,\\
 0,&x\le0 .
 \end{cases}
\]
By scaling, $P^\theta_{is} b_j=s^{ij\omega}$ for every integer $j$. Define
\[
 k_n(x)=2^{-n}\sum_{j=0}^n\binom nj b_{n-2j}(x).
\]
Conjugate terms pair up, so $k_n$ is real. The binomial theorem and Lemma~\ref{res:9} give
\[
 P^\theta_{is} k_n=\cos^n(\omega\log s),\qquad
 \|k_n\|_\infty\le L^n,\qquad L=Ce^{2\omega}.
\]
For $0<\varepsilon<R/[L(M+1)]$ define
\[
 K(x,dy)=q_0(y)\left(1+\sum_{n\ge1}\varepsilon^n a_n(y)k_n(x)\right)dy.
\]
The series is uniformly absolutely convergent and has modulus at most $M\sum_{n\ge1}(\varepsilon L/R)^n<1$. The density is therefore positive and Borel, and every row integrates to one. Integrating term by term against $P^\theta_{is}$ gives $q_{\varepsilon\cos(\omega\log s)}(y)$, as required.\nobreak\hspace{0.7em}\hfill$\square$

\Needspace{8\baselineskip}\subsection{Simultaneous variation of three parameters}\label{sec:6.3}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{10}{Corollary}\textbf{.} Fix $\theta,A,\omega$ as in Theorem~\ref{res:8}, and let $\varphi_1,\varphi_2,\varphi_3$ be real trigonometric polynomials. For all sufficiently small $\varepsilon>0$ (depending on $\theta,A,\omega$ and the $\varphi_j$), a single kernel realizes
\[
 P^\theta_{is}K=P_{u(s)+iv(s)}^{(A,E(s))},\qquad
 (u(s),v(s)-1,E(s))=\varepsilon(\varphi_1,\varphi_2,\varphi_3)(\omega\log s)
\]
for every $s>0$. Thus among the four parameters only the exponent is forced to be constant on this curve.

\par\smallskip\noindent\emph{Proof.} Write $q_a$ for the target density at $a=(u,v-1,E)$ and fixed $A$. On a small complex polydisk about zero the ratio $q_a(y)/q_0(y)$ is holomorphic and uniformly bounded in real $y$. Indeed, the two bases $v\pm i(y-u)$ have positive real parts, moduli comparable to $1+|y|$ and bounded arguments. Their exponents sum to $-2A$, so the numerator is bounded by a constant times $(1+|y|)^{-2A}$, comparable to $q_0(y)$. The normalizing integral stays nonzero by Section~\ref{sec:2}. Hence for some $M,R>0$,
\[
 q_a(y)/q_0(y)=1+\sum_{|\mathbf{j}|\ge1}a^{\mathbf{j}} d_{\mathbf{j}}(y),\qquad
 |d_{\mathbf{j}}(y)|\le MR^{-|\mathbf{j}|},\qquad \int d_{\mathbf{j}} q_0=0 ,
\]
where $\mathbf{j}$ ranges over triples of nonnegative integers and $|\mathbf{j}|$ is their sum.

Take $D_0$ at least the largest trigonometric degree and $B\ge1$ at least the largest sum of absolute Fourier coefficients of the three polynomials. For $n=|\mathbf{j}|\ge1$, the product $\varphi^{\mathbf{j}}$ has degree at most $D_0 n$ and coefficient sum in absolute value at most $B^n$ by convolution. Replacing each mode $e^{i\ell t}$ by $b_\ell(x)$ from Section~\ref{sec:6.2} gives a real function $k_{\mathbf{j}}$ with
\[
 P^\theta_{is} k_{\mathbf{j}}=\varphi^{\mathbf{j}}(\omega\log s),\qquad
 \|k_{\mathbf{j}}\|_\infty\le (BCe^{2D_0\omega})^n.
\]
Use the density $q_0(y)(1+\sum_{|\mathbf{j}|\ge1}\varepsilon^{|\mathbf{j}|}d_{\mathbf{j}}(y)k_{\mathbf{j}}(x))$. The perturbation inside parentheses is absolutely bounded by
\[
 M\sum_{n\ge1}\binom{n+2}{2}(\varepsilon BCe^{2D_0\omega}/R)^n,
\]
which tends to zero with $\varepsilon$. Taking $\varepsilon$ small also ensures $v(s)>0$. Normalization and the output identity follow by termwise integration as in Theorem~\ref{res:8}.\nobreak\hspace{0.7em}\hfill$\square$

\Needspace{12\baselineskip}\section{Monotone profiles for symmetric sources}\label{sec:7}

\Needspace{8\baselineskip}\subsection{Bounded changes of location, scale and skewness}\label{sec:7.1}

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{11}{Proposition}\textbf{.} Let $\theta=(\alpha,0)$ with $\alpha>1/2$, and fix $A>1/2$. Suppose $g_1,g_2,g_3$ are bounded and continuous on $|\Im z|\le c$ for some $c>\pi/2$, holomorphic in the interior and real on the real axis. For all sufficiently small $\varepsilon>0$ (depending on $\theta,A,c$ and the $g_j$), there is a Borel Markov kernel $K$ such that
\[
 P^\theta_{is}K=P_{u(s)+iv(s)}^{(A,E(s))}\qquad(s>0),
\]
where
\[
 (u(s),v(s)-1,E(s))=\varepsilon(g_1,g_2,g_3)(\log s).
\]
In particular, taking $\pi/2<c<\pi$ gives the strictly increasing scale and strictly decreasing skewness parameter
\[
 u(s)=0,\qquad v(s)=1+\varepsilon s/(1+s),\qquad
 E(s)=\varepsilon/(1+s)^2 .
\]

\par\smallskip\noindent\emph{Proof.} We construct a bounded right inverse for averaging along this scale family. For a single function $g$ as above we seek a bounded real Borel function $k$ with $P_{is}^\theta k=g(\log s)$ and $\|k\|_\infty\le B_{\alpha,c}\|g\|_\infty$, where the norm on the right is on the closed strip.

Use the Fourier convention $\widehat h(\lambda)=\int e^{-i\lambda t}h(t)\,dt$. If $X\sim P_i^\theta$, the law $\mathsf L$ of $-\log|X|$ has transform $\mu_0(\lambda)=2\mu(\lambda)$ by symmetry. By the gamma formula in Lemma~\ref{res:9},
\[
 m(\lambda)=\frac{1}{2\mu_0(\lambda)\cosh(c\lambda)}
\]
is the transform of a real integrable function $h$. To see this, the reciprocal gamma factors extend $1/\mu_0$ to an entire function. Fix $0<\delta<\pi/(2c)$. The factor $\cosh(c\lambda)$ has no zeros on $|\Im\lambda|\le\delta$. Uniform Stirling estimates there give
\[
 |m(\lambda)|\le C(1+|\Re\lambda|)^N
 \exp\bigl(-(c-\pi/2)|\Re\lambda|\bigr)
\]
for some $C,N$. Moving the inverse Fourier contour to height $\pm\delta$ according to the sign of $t$ gives $|h(t)|\le C'e^{-\delta|t|}$. Reality follows from $m(-\lambda)=\overline{m(\lambda)}$ on the real axis.

Let $\Pi_c$ denote the restriction of harmonic measure to one edge of the strip as seen from zero, expressed in the horizontal coordinate. The measures on the two edges coincide by reflection in the real axis, and each is even by reflection in the imaginary axis. Each has mass $1/2$. The strip Poisson formula follows by mapping the strip to the right half-plane by $z\mapsto\exp(\pi z/(2c))$ and applying the bounded harmonic Poisson formula there. In particular,
\[
 g(t)=(\Pi_c*G)(t),\qquad G(t)=g(t+ic)+g(t-ic).
\]
For $g$ real on the real axis, reflection gives $g(\bar z)=\overline{g(z)}$ throughout the closed strip, so \mbox{$G(t)=2\Re g(t+ic)$} is real. The Poisson formula itself holds for complex-valued boundary data by applying it to the real and imaginary parts. Applying it to $e^{i\lambda z}$ for real $\lambda$ gives $\widehat{\Pi}_c(\lambda)=1/(2\cosh(c\lambda))$. Thus $\mathsf L*h=\Pi_c$ by uniqueness of Fourier transforms of finite measures. Define $k(0)=0$ and $k(x)=(h*G)(\log|x|)$ for $x\ne0$. Then
\[
 P_{is}^\theta k=(\mathsf L*h*G)(\log s)=g(\log s),\qquad
 \|k\|_\infty\le 2\|h\|_1\|g\|_\infty .
\]
Thus $B_{\alpha,c}=2\|h\|_1$ works. All convolutions are justified by boundedness of $G$ and integrability of $h$.

\Needspace{18\baselineskip}We now apply the right inverse directly to a density ratio. Write $\mathbf g=(g_1,g_2,g_3)$ and use the densities from Section~\ref{sec:6.3}. Set
\[
 R_z(y)=\frac{q_{\varepsilon\mathbf g(z)}(y)}{q_0(y)},\qquad
 G_y(t)=R_{t+ic}(y)+R_{t-ic}(y).
\]
For small $\varepsilon$ the parameter vectors stay in a smaller polydisk than the one used in Corollary~\ref{res:10}. The uniform bound there and Cauchy's derivative estimates give
\[
 \sup_{|\Im z|\le c,\ y\in\mathbb R}|R_z(y)-1|\le C_0\varepsilon.
\]
For each $y$, $R_z(y)$ is continuous on the closed strip, holomorphic inside and real on the real axis. Define
\[
 K(x,dy)=q_0(y)w(x,y)\,dy,\qquad w(x,y)=
 \begin{cases}
 (h*G_y)(\log|x|),&x\ne0,\\
 1,&x=0 .
 \end{cases}
\]
The multiplier $w$ is real by reflection and jointly Borel by integration. Since $\int h=\widehat h(0)=1/2$,
\[
 \|h*G_y-1\|_\infty
 =\|h*(G_y-2)\|_\infty
 \le 2\|h\|_1 C_0\varepsilon<1
\]
after decreasing $\varepsilon$ if necessary. Thus every row is positive. The integral $\int q_0(y)R_z(y)\,dy$ equals one on the real axis and hence on the closed strip by holomorphic continuation and dominated convergence. Consequently $\int q_0(y)G_y(t)\,dy=2$, and Fubini's theorem gives mass $2\int h=1$ for each nonzero input. The row at zero also has mass one. Applying the averaging identity to $R_z(y)$ for each $y$ gives output density $q_0(y)R_{\log s}(y)$, since the source assigns zero mass to $x=0$.

For the example, the functions $0$, $e^z/(1+e^z)$ and $(1+e^z)^{-2}$ are bounded on the indicated strip since $c<\pi$.\nobreak\hspace{0.7em}\hfill$\square$

\Needspace{8\baselineskip}\subsection{An explicit kernel with unbounded output scale}\label{sec:7.2}

The preceding example has bounded scale. The following construction allows the scale to grow without bound and gives the row density in closed form.

\par\medskip\Needspace{4\baselineskip}\noindent \resulthead{12}{Proposition}\textbf{.} For every $\alpha\ge1$ and $\tau>0$, and all sufficiently small $\varepsilon>0$ depending only on $\tau$, there is a Borel Markov kernel $K$ such that
\[
 P_{is}^{(\alpha,0)}K=P_{i(s+\tau)}^{(1,\varepsilon/(1+s)^2)}
 \qquad(s>0).
\]

\par\smallskip\noindent\emph{Proof.} We first take $\alpha=1$. For $\Re w\ge0$ put $v=w+\tau$, $\chi=\varepsilon/(1+w)^2$ and define
\[
 \psi(w,y)=\frac{\log(v+iy)-\log(v-iy)}{2i},\qquad
 q_w(y)=\frac{\chi}{2\sinh(\pi \chi/2)}\,\frac{v}{v^2+y^2}\exp(\chi\psi(w,y)).
\]
Use principal logarithms and the removable value $1/\pi$ at $\chi=0$. Take $0<\varepsilon\le1/2$, so the prefactor is holomorphic on a neighborhood of all possible $\chi$. For real $w=s>0$, $\psi(s,y)=\arctan(y/v)$, and substitution of this angle gives the normalized density on the right of the claim.

We will use $K(x,dy)=\Re q_{-ix}(y)\,dy$. We verify that these are probability measures before applying the Poisson formula.

\par\medskip\Needspace{4\baselineskip}\noindent \textbf{Mass.} On each compact subset of the closed right half-plane, $q_w(y)$ is bounded by $C/(1+y^2)$ uniformly in $y$. Indeed, $\Re v\ge\tau$ keeps the factors away from zero, and as $|y|\to\infty$ both moduli are comparable to $|y|$ with bounded arguments. Thus $\int_{\mathbb R}q_w(y)\,dy$ is holomorphic in the interior and continuous up to the boundary. Its value is one on the positive axis, hence also on the boundary.

\par\medskip\Needspace{4\baselineskip}\noindent \textbf{Positivity.} Write $q_w^0(y)=v/[\pi(v^2+y^2)]$. At $w=-ix$ partial fractions give
\[
 \Re q^0_{-ix}(y)=\frac{\tau}{2\pi}
 \left(\frac1{\tau^2+(x-y)^2}+\frac1{\tau^2+(x+y)^2}\right)
\]
and
\[
 \frac{|q^0_{-ix}(y)|}{\Re q^0_{-ix}(y)}
 =\frac{|v|\,|v^2+y^2|}{\tau(|v|^2+y^2)}
 \le\frac{\sqrt{\tau^2+x^2}}{\tau}.
\]
The moduli $|v+iy|$ and $|v-iy|$ differ by at most $2|x|$ by comparing $v+iy$ with $\overline{v-iy}$. Each is at least $\tau$. Therefore
\[
 |\psi(-ix,y)|\le\tfrac12\bigl(\pi+\log(1+2|x|/\tau)\bigr).
\]
Since $|\chi|=\varepsilon/(1+x^2)$, the product $\chi\psi$ is uniformly bounded. The factor $\pi \chi/(2\sinh(\pi \chi/2))$ equals $1+O(|\chi|^2)$, and $|\exp(z)-1|\le |z|\exp(|z|)$. Hence
\[
 \left|\frac{q_{-ix}(y)}{q^0_{-ix}(y)}-1\right|
 \le C_\tau\varepsilon\,\frac{\log(2+|x|)}{1+x^2}.
\]
Multiplication by the preceding modulus-to-real-part bound gives
\[
 |\Re(q_{-ix}-q^0_{-ix})|\le C'_\tau\varepsilon\,\Re q^0_{-ix}
\]
uniformly in $x,y$. Choosing $C'_\tau\varepsilon<1$ proves positivity. Joint continuity of the row density gives Borel measurability.

\par\medskip\Needspace{4\baselineskip}\noindent \textbf{Output.} For fixed $y$, $q_w(y)$ is holomorphic in the right half-plane and continuous on its closure. It is bounded there since it is $O_y(1/|w|)$ at infinity. The half-plane Poisson formula for its real part gives
\[
 \int_{\mathbb R}\frac{s}{\pi(s^2+x^2)}\Re q_{-ix}(y)\,dx
 =\Re q_s(y)=q_s(y).
\]
This proves the identity for the Cauchy source. For $\alpha>1$ first apply the second kernel in Example~\ref{res:6} with $\alpha'=1$, then the kernel just constructed.\nobreak\hspace{0.7em}\hfill$\square$

\section*{AI use disclosure}\addcontentsline{toc}{section}{AI use disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for the initial research, the development and verification of the mathematical arguments, the literature search, the drafting and revision of the manuscript, and the preparation and checking of the LaTeX source and PDF. Its contributions included the positive-area extension, the two-state comparison, the log-scale estimate for asymmetric sources, the contour-shift proof and uniform estimates in Lemma~\ref{res:9}, and the development of the proofs of Corollary~\ref{res:10} and Proposition~\ref{res:11}.

Claude Opus 5.6 (Anthropic) provided AI review and checked the typesetting. It proposed the open-set and analytic-curve tests, the additional output laws, the centered-scale examples, and the variable-skewness constructions, with proof arguments. It also proposed the shorter Gaussian argument, the skewness bound, the smooth-curve example, the simultaneous parameter variation in Corollary~\ref{res:10}, and the strip inversion argument and direct density-ratio formula in Proposition~\ref{res:11}.

\begingroup\small\phantomsection
\endgroup
\end{document}